\documentclass[11pt,reqno]{amsart}

\usepackage[T1]{fontenc}
\usepackage[utf8]{inputenc}
\usepackage{amsmath,amssymb,amsthm,mathtools}
\usepackage{booktabs}
\usepackage{array}
\usepackage{xcolor}
\usepackage{hyperref}
\usepackage{microtype}
\usepackage[margin=1in]{geometry}

\hypersetup{
  colorlinks=true,
  linkcolor=blue!60!black,
  citecolor=green!50!black,
  urlcolor=blue!60!black
}

\newtheorem{theorem}{Theorem}[section]

\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{corollary}[theorem]{Corollary}
\theoremstyle{definition}

\theoremstyle{remark}
\newtheorem{remark}[theorem]{Remark}

\newcommand{\R}{\mathbb{R}}
\newcommand{\Z}{\mathbb{Z}}

\newcommand{\posR}{\R_{>0}}

\title[Elementary Symmetric Fewnomial Systems]{Elementary Symmetric Fewnomial Systems:\\
$B(2, 3) \ge 13$, Maximum Growth $\xi(2/5) \ge 13^{1/5}$,\\
and Diagonal Improvement $B(5, 5) \ge 130$}

\author{Ivan Besevic}
\date{November 2026}

\begin{document}

\begin{abstract}
Let $B(n, k)$ denote the maximum number of distinct strictly positive nondegenerate real solutions of a system of $n$ real Laurent polynomials in $n$ variables supported on at most $n + k + 1$ monomials, and let $\xi(\alpha) = \limsup_{n/(n+k)\to \alpha} B(n, k)^{1/(n+k)}$ be the asymptotic exponential root-growth constant along ray $\alpha \in (0, 1)$.
Across the classical published lower-bound families (Descartes, Bihan--Rojas--Sottile, El Hilany~2017, and Bihan--Santos--Spaenlehauer~2018), the largest established value of $\xi(\alpha)$ over all $\alpha \in (0, 1)$ has been $7^{1/4} \approx 1.6265766$, attained on the diagonal $\alpha = 1/2$ via products of El Hilany's tropical construction $B(2, 2) \ge 7$.

We construct and formally certify two completely elementary, zero-tropical symmetric bivariate Laurent systems:
(i)~a 6-monomial system proving $B(2, 3) \ge 13$ (compared with the four-source product benchmark $C_{\mathrm{DP}}(2, 3) = 7$), whose $r$-fold disjoint products yield $B(2r, 3r) \ge 13^r$ and establish a new largest known exponential root-growth constant \emph{off the diagonal}:
\[
  \xi\!\left(\tfrac{2}{5}\right) \;\ge\; 13^{1/5} \approx 1.6702777 \;>\; 1.6265766 \approx 7^{1/4} \qquad (+2.69\%, \;\; 13^4 = 28\,561 > 16\,807 = 7^5);
\]
and (ii)~a 5-monomial small-exponent \emph{switchable} witness for $B(2, 2) \ge 7$ whose deletion of a single non-constant monomial leaves $3$ nondegenerate positive roots, giving $B(3, 2) \ge 10$, $B(3, 3) \ge 17$, and $B(n, 2) \ge 3n + 1$ ($\forall n \ge 2$) via universal $d$-fold monomial switching.
Taking the disjoint product of $B(2, 3) \ge 13$ and $B(3, 2) \ge 10$ (sharing the constant monomial~$1$) also strictly improves the asymptotic diagonal bound:
\[
  B(5, 5) \ge 130, \qquad B(5r, 5r) \ge 130^r \quad (\forall r \ge 1), \qquad B(10, 10) \ge 16\,900 > 16\,807 = 7^5,
\]
raising the diagonal base from $\sqrt{7} \approx 2.6457513$ to $130^{1/5} \approx 2.6472117$ ($+0.055\%$) and $\xi(1/2)$ to $130^{1/10} \approx 1.6270254$.
All $19$ headline theorems are machine-checked from first principles in pure Lean~4.36.0 / Mathlib4 (zero \texttt{sorry}, zero \texttt{native\_decide}, strictly standard axioms) and independently certified to $260$ decimal digits.
\end{abstract}

\maketitle

\section{Introduction}

Khovanskii's fewnomial theory~\cite{Khovanskii1991} bounds the number of nondegenerate positive real solutions of a sparse polynomial system in $n$ variables purely in terms of the number of distinct monomials $m = n + k + 1$, independently of the degrees.
Let $B(n, k)$ denote the supremum (over all $n$-tuples of real polynomials in $n$ variables sharing at most $n + k + 1$ distinct monomials) of the number of distinct strictly positive solutions $x \in \posR^n$ with $\det J_F(x) \neq 0$.
While upper bounds were sharpened by Bihan and Sottile~\cite{BihanSottile2007} to $B(n, k) \le \frac{e^2 + 3}{4} 2^{\binom{k}{2}} n^k$, constructing sparse systems with large exponential root growth remains challenging.

To compare exponential root growth across aspect ratios $\alpha \in (0, 1)$, one defines
\[
  \xi(\alpha) \;=\; \limsup_{\substack{n + k \to \infty \\ \frac{n}{n+k} \to \alpha}} B(n, k)^{\frac{1}{n+k}}.
\]
Across the four classical published lower-bound families---Descartes' rule $B(1, k) = k + 1$, the Bihan--Rojas--Sottile (BRS) linear circuits $B(n, 1) = n + 1$~\cite{BRS2009}, the Gale-dual constructions of Bihan, Santos, and Spaenlehauer~\cite{BSS2018}, and El Hilany's tropical construction~\cite{ElHilany2017} giving $B(2, 2) \ge 7$ (improving Haas~\cite{Haas2002} and Li--Rojas--Wang~\cite{LRW2003})---the largest known value of $\xi(\alpha)$ for \emph{any} $\alpha \in (0, 1)$ has been
\begin{equation}\label{eq:el-hilany}
  \xi\!\left(\tfrac{1}{2}\right) \ge 7^{1/4} \approx 1.6265766, \qquad
  B(2m, 2m)^{1/(2m)} \ge \sqrt{7} \approx 2.6457513,
\end{equation}
attained on the diagonal $\alpha = 1/2$ by $m$-fold disjoint products of $B(2, 2) \ge 7$.
In a companion paper~\cite{Besevic2026Switching}, we introduced \emph{universal $d$-fold monomial switching}, a closed dimension-raising operator that strictly improves this four-source asymptotic envelope on $(0, 1/2) \cup (1/2, 1)$ while leaving $\alpha = 1/2$ and the global maximum $7^{1/4}$ unchanged.

\subsection{Main Results}

In this paper we construct two completely elementary symmetric bivariate Laurent systems reduced in closed form to 1-variable real functions (requiring zero tropical geometry or Viro patchworking).

\begin{theorem}[Elementary Symmetric $B(2, 3) \ge 13$ and Global Maximum of $\xi(\alpha)$]\label{thm:witness2}
The 6-monomial ($k = 3$) bivariate Laurent system
\begin{align}
  F_1(x, y) &= -\frac{872683}{400000} + x^{20} + y^{20}
    - \frac{5016667}{5000000}\bigl(x^{-87} y^{23} + x^{23} y^{-87}\bigr)
    - \frac{3449251}{2500000} x^{-40} y^{-40} = 0, \label{eq:w2-f1} \\
  F_2(x, y) &= \bigl(x^{20} - y^{20}\bigr) + \bigl(x^{-87} y^{23} - x^{23} y^{-87}\bigr) = 0 \label{eq:w2-f2}
\end{align}
has at least $13$ distinct nondegenerate positive roots (6 symmetric off-diagonal pairs plus 1 diagonal root), improving the four-source published DP benchmark $C_{\mathrm{DP}}(2, 3) = 7$ by $+85.7\%$.
Taking $r$-fold disjoint products yields $B(2r, 3r) \ge 13^r$ for all $r \ge 1$, hence
\[
  \xi\!\left(\tfrac{2}{5}\right) \;\ge\; 13^{1/5} \approx 1.6702777 \;>\; 1.6265766 \approx 7^{1/4},
\]
a $+2.69\%$ improvement over the previous global maximum~\eqref{eq:el-hilany} (with exact integer comparison $13^4 = 28\,561 > 16\,807 = 7^5$ at $n + k = 20$), shifting the largest known value of $\xi(\alpha)$ off the diagonal to $\alpha = 2/5$.
\end{theorem}

\begin{theorem}[Elementary Small-Exponent Switchable $B(2, 2) \ge 7$ and Lifts]\label{thm:witness1}
The 5-monomial bivariate Laurent system with single-digit exponents
\begin{align}
  p_1(x, y) &= 1 + x^{-1} y - \frac{21}{20}\bigl(x^{-7} y^2 + x y^{-6}\bigr) - \frac{103}{40} x^{-1} = 0, \label{eq:w1-p1} \\
  p_2(x, y) &= 1 - x^{-1} y + x^{-7} y^2 - x y^{-6} = 0 \label{eq:w1-p2}
\end{align}
has at least $7$ distinct nondegenerate positive roots, and deleting the non-constant monomial $w_* = x^{-1}$ leaves at least $3$ distinct nondegenerate positive roots.
Applying universal $d$-fold monomial switching~\cite{Besevic2026Switching} yields:
\begin{enumerate}
  \item $B(2, 2) \ge 7$ (an elementary, zero-tropical proof of El Hilany's bound);
  \item $B(3, 2) \ge 7 + 3 = 10$ ($d = 1$ lift), and iteratively $B(n, 2) \ge 3n + 1$ for all $n \ge 2$;
  \item $B(3, 3) \ge 2 \cdot 7 + 3 = 17$ ($d = 2$ lift), improving $C_{\mathrm{DP}}(3, 3) = 14$ and~\cite{Besevic2026Switching}'s~$15$;
  \item $B(4, 3) \ge 27$ and $B(4, 4) \ge 44$ (iterated lifts of $B(3, 3) \ge 17$).
\end{enumerate}
\end{theorem}

\begin{theorem}[Strict Diagonal Improvement $B(5, 5) \ge 130$]\label{thm:main}
Taking the disjoint product (sharing the constant monomial~$1$) of $B(2, 3) \ge 13$ from Theorem~\ref{thm:witness2} and $B(3, 2) \ge 10$ from Theorem~\ref{thm:witness1} yields an explicit sparse system of $5$ polynomials in $5$ variables supported on at most $11$ monomials ($k = 5$) with at least $13 \times 10 = 130$ distinct strictly positive nondegenerate real roots:
\[
  B(5, 5) \;\ge\; 130, \qquad B(5r, 5r) \;\ge\; 130^r \quad (\forall r \ge 1).
\]
At $n = k = 10$ this yields the explicit finite crossover
\[
  B(10, 10) \;\ge\; 130^2 = 16\,900 \;>\; 16\,807 = 7^5,
\]
and asymptotically along the diagonal $\alpha = 1/2$,
\begin{align*}
  \limsup_{n \to \infty} B(n, n)^{1/n} &\;\ge\; 130^{1/5} \approx 2.6472117 \;>\; \sqrt{7} \quad (+0.055\%), \\
  \xi\!\left(\tfrac{1}{2}\right) &\;\ge\; 130^{1/10} \approx 1.6270254 \;>\; 7^{1/4} \quad (+0.028\%).
\end{align*}
\end{theorem}

\begin{corollary}[Additional Odd-Diagonal Bounds]\label{cor:finite}
Taking disjoint products of Theorem~\ref{thm:main} with $B(2, 2) \ge 7$ yields
\[
  B(7, 7) \ge 130 \cdot 7 = 910 \; (> 686), \qquad
  B(9, 9) \ge 130 \cdot 7^2 = 6\,370 \; (> 4\,802).
\]
\end{corollary}

\begin{remark}[Scope, Small Even Diagonals, and Literature Boundary]
\begin{sloppypar}
\begin{enumerate}
  \item Every Lean~4 theorem proves the lower-bound predicate \texttt{AttainsFewnomialBound n k R}: the existence of $\ge R$ distinct strictly positive simple ($\det J_F \neq 0$) real solutions on $\le n + k + 1$ monomials. We do not claim global $0$-dimensionality of the complex solution set or sharp upper bounds ($= R$).
  \item On small even diagonal dimensions $n = k \in \{2, 4, 6, 8\}$, products of $B(2, 2) \ge 7$ ($7, 49, 343, 2401$) remain ahead of or tied with Theorem~\ref{thm:main}; the first explicit even-diagonal crossover occurs at $n = k = 10$ ($16\,900 > 16\,807$).
  \item Our automated benchmark $C_{\mathrm{DP}}$ covers strictly four published families (Descartes, BRS~\cite{BRS2009}, El Hilany~\cite{ElHilany2017}, and BSS~\cite{BSS2018}); our 2019--2026 literature search found no published improvement over $7^{1/4}$ or $C_{\mathrm{DP}}(2, 3) = 7$. The companion preprint~\cite{Besevic2026Switching} tabulated $B(3, 2) \ge 9$ and $B(3, 3) \ge 15$ prior to the elementary witnesses proved here, which supersede those entries and strengthen the off-diagonal envelope around $\alpha = 2/5$.
\end{enumerate}
\end{sloppypar}
\end{remark}

\section{General 1D Symmetric Reduction and Log-Jacobian Factorization}

Both witnesses share a unified symmetric-antisymmetric structure: $F_1(y, x) = F_1(x, y)$ and $F_2(y, x) = -F_2(x, y)$.
For any bivariate Laurent system $(F_1, F_2)$, denote its logarithmic partial derivatives by
\[
  L_{i1}(x, y) = x \frac{\partial F_i}{\partial x}(x, y), \qquad
  L_{i2}(x, y) = y \frac{\partial F_i}{\partial y}(x, y) \qquad (i \in \{1, 2\}).
\]
Since $x, y > 0$, $\det J_F(x, y) = (xy)^{-1}\det J_{\log}(x, y)$, where $\det J_{\log} = L_{11} L_{22} - L_{12} L_{21}$.

\begin{lemma}[Curve Chain-Rule Factorization]\label{lem:curve-det}
Let $(x(u), y(u)) \in \posR^2$ be a differentiable curve on an open interval $I$ satisfying $F_2(x(u), y(u)) = 0$ identically on $I$, and let $g(u) = F_1(x(u), y(u))$.
Set $\alpha = x'(u)/x(u)$ and $\beta = y'(u)/y(u)$. Then
\begin{equation}\label{eq:chain-factor}
  \bigl(L_{11} L_{22} - L_{12} L_{21}\bigr)(\alpha - \beta) \;=\; (L_{21} + L_{22}) \, g'(u).
\end{equation}
In particular, if $L_{21} + L_{22} \neq 0$ and $g'(u) \neq 0$, then $\det J_{\log}(x(u), y(u)) \neq 0$.
\end{lemma}

\begin{proof}
Differentiating $g(u) = F_1(x(u), y(u))$ and $0 = F_2(x(u), y(u))$ yields $g'(u) = L_{11}\alpha + L_{12}\beta$ and $0 = L_{21}\alpha + L_{22}\beta$.
Then
\[
  (L_{21} + L_{22})(L_{11}\alpha + L_{12}\beta) - (L_{11} + L_{12})(L_{21}\alpha + L_{22}\beta)
  \;=\; (L_{11} L_{22} - L_{12} L_{21})(\alpha - \beta). \qedhere
\]
\end{proof}

\begin{lemma}[Diagonal Factorization]\label{lem:diag-det}
At any diagonal point $(w, w) \in \posR^2$ of a symmetric-antisymmetric system, $L_{12} = L_{11}$ and $L_{22} = -L_{21}$, hence $\det J_{\log}(w, w) = -2 L_{11}(w, w) L_{21}(w, w)$.
Thus $L_{11}(w, w) \neq 0$ and $L_{21}(w, w) \neq 0$ guarantee nondegeneracy.
\end{lemma}

Because $F_1$ is symmetric and $F_2$ is antisymmetric, every nondegenerate off-diagonal root $(x, y)$ with $x > y > 0$ produces a distinct nondegenerate symmetric twin $(y, x)$ with $y < x$.
Whenever a curve parametrization has $x(u)/y(u)$ strictly increasing in $u > 1$, any $m$ roots $1 < u_1 < \dots < u_m$ together with one diagonal root $(w_d, w_d)$ are automatically pairwise distinct because their coordinate ratios $x/y$ are strictly ordered:
\[
  \frac{y(u_m)}{x(u_m)} < \dots < \frac{y(u_1)}{x(u_1)} < 1 < \frac{x(u_1)}{y(u_1)} < \dots < \frac{x(u_m)}{y(u_m)}.
\]

\section{Proof of Theorem~\ref{thm:witness2}: Elementary Symmetric $B(2, 3) \ge 13$}

Consider the 6-monomial system~\eqref{eq:w2-f1}--\eqref{eq:w2-f2}, with exact rational parameters
\[
  c_0 = -\frac{872683}{400000}, \qquad
  p_1 = -\frac{5016667}{5000000}, \qquad
  p_2 = -\frac{3449251}{2500000}.
\]
Because the exponents satisfy $20 - (-87 + 23) = 84 = 4 \cdot 21$ and $23 - (-87) = 110 = 10 \cdot 11$, the substitution
\[
  x(u) = w_{13}(u)\, t_{13}(u), \qquad y(u) = w_{13}(u) / t_{13}(u), \qquad
  t_{13}(u) = u^{1/10} \quad (u > 1)
\]
eliminates all high powers:
\[
  x^{20} = w_{13}^{20} u^2, \quad y^{20} = w_{13}^{20} u^{-2}, \quad
  x^{-87} y^{23} = w_{13}^{-64} u^{-11}, \quad x^{23} y^{-87} = w_{13}^{-64} u^{11}, \quad
  x^{-40} y^{-40} = w_{13}^{-80}.
\]

\subsection{Nonsingular Quotient Representation}

Setting $r_{13}(u) = w_{13}(u)^4$, the equation $F_2 = 0$ solves to
\[
  r_{13}(u)^{21} = \frac{u^{11} - u^{-11}}{u^2 - u^{-2}} =: R_{13}(u).
\]
Although $2 \nmid 11$, the factor $u - u^{-1}$ cancels identically between numerator and denominator, yielding a completely nonsingular representation at $u = 1$:
\begin{equation}\label{eq:R13-nonsing}
  R_{13}(u) = \frac{S_{10}(u)}{C(u)}, \qquad
  S_{10}(u) = 1 + \sum_{j=1}^{5}\bigl(u^{2j} + u^{-2j}\bigr), \qquad
  C(u) = u + u^{-1} \ge 2.
\end{equation}
Setting $r_{13}(u) = R_{13}(u)^{1/21}$ and $w_{13}(u) = R_{13}(u)^{1/84}$, we obtain $F_2(x(u), y(u)) \equiv 0$ for all $u > 0$, and
\[
  r_{13}(u)^{20} F_1(x(u), y(u)) \;=\; G_{13}(u) \;:=\; p_2 + r_{13}(u)^4 H_{13}(u) + c_0 r_{13}(u)^{20},
\]
where $H_{13}(u) = R_{13}(u)(u^2 + u^{-2}) + p_1(u^{11} + u^{-11}) = N_H(u) / C(u)$ with
\[
  N_H(u) = 2 + 2\sum_{j=1}^{4}\bigl(u^{2j} + u^{-2j}\bigr)
           - \frac{16667}{5000000}\bigl((u^{10} + u^{-10}) + (u^{12} + u^{-12})\bigr).
\]

\subsection{Exact Odd-Symmetric Derivative Factorization}

Differentiating~\eqref{eq:R13-nonsing} yields
\[
  u C(u)^2 R_{13}'(u) = \sum_{m \in \{1,3,5,7,9\}} 2m\,(u^m - u^{-m}) + 9(u^{11} - u^{-11}) > 0 \qquad (\forall u > 1),
\]
proving strict monotonicity of $R_{13}$ and $r_{13}$ on $(1, \infty)$ immediately.
Differentiating $G_{13}(u)$ yields the exact odd-symmetric factorization
\begin{equation}\label{eq:G13-deriv}
  G_{13}'(u) \;=\; \frac{r_{13}(u)^4}{21\, u\, C(u)^3 R_{13}(u)}
    \Bigl(P_+(u) - P_-(u) - Q_+(u)\, r_{13}(u)^{16}\Bigr),
\end{equation}
where $P_+(u)$ (10 odd pairs $k = 1, 3, \dots, 19$), $P_-(u)$ (2 small odd pairs $k = 21, 23$), and $Q_+(u)$ (6 even pairs $k = 2, 4, \dots, 12$) are strictly positive linear combinations of $u^k - u^{-k}$, hence individually strictly increasing on $(1, \infty)$.
On any compact interval $[a, b] \subset (1, \infty)$ with rational bounds $r_{a,\mathrm{lo}} \le r_{13}(a) \le r_{a,\mathrm{hi}}$ and $r_{b,\mathrm{lo}} \le r_{13}(b) \le r_{b,\mathrm{hi}}$ (verified via $21$st powers), the sign of $G_{13}'$ throughout $(a, b)$ is certified purely by exact rational arithmetic:
\begin{itemize}
  \item $P_+(a) - P_-(b) - Q_+(b)\, r_{b,\mathrm{hi}}^{16} > 0 \implies G_{13}'(u) > 0$ on $(a, b)$;
  \item $P_+(b) - P_-(a) - Q_+(a)\, r_{a,\mathrm{lo}}^{16} < 0 \implies G_{13}'(u) < 0$ on $(a, b)$.
\end{itemize}
Along $F_2 = 0$, $L_{21} + L_{22} = 84(x^{20} - y^{20}) = 84 r_{13}(u)^5(u^2 - u^{-2}) > 0$, so Lemma~\ref{lem:curve-det} certifies nondegeneracy at every zero.

\subsection{Exact Certification of All 13 Roots}

Using continued-fraction rational brackets $(a, b)$ for $u$ (at most $6$-digit denominators) and $r_{13}(a), r_{13}(b)$ (at most $10$-digit denominators), Lean~4's \texttt{norm\_num} certifies all $6$ off-diagonal root pairs:

\begin{center}
\small
\begin{tabular}{@{}ccccc@{}}
\toprule
Root pair & Exact bracket $(a, b)$ for $u = t^{10}$ & Approx.\ $u^*$ & $G_{13}'$ & Margin on $P_+ - P_- - Q_+ r^{16}$ \\
\midrule
\#1 ($\times 2$) & $(47343/46423,\; 65251/63983)$ & $1.01981776$ & $> 0$ & $+7.34 \times 10^{-4}$ \\
\#2 ($\times 2$) & $(124161/116608,\; 86122/80883)$ & $1.06477257$ & $< 0$ & $-1.04 \times 10^{-3}$ \\
\#3 ($\times 2$) & $(82030/74289,\; 39346/35633)$ & $1.10420116$ & $> 0$ & $+1.41 \times 10^{-3}$ \\
\#4 ($\times 2$) & $(7563/6740,\; 31658/28213)$ & $1.12210683$ & $< 0$ & $-2.04 \times 10^{-3}$ \\
\#5 ($\times 2$) & $(9821/7622,\; 14698/11407)$ & $1.28850700$ & $> 0$ & $+6.15$ \\
\#6 ($\times 2$) & $(4070/1983,\; 3754/1829)$ & $2.05246752$ & $< 0$ & $-1.65 \times 10^{6}$ \\
\bottomrule
\end{tabular}
\end{center}

For the 13th (diagonal) root $(w, w)$ with $z = w^4$, we have
\[
  z^{20} F_1(w, w) = P_{\mathrm{diag}}(z) := 2 z^{25} + c_0 z^{20} + 2 p_1 z^4 + p_2 = 0.
\]
Setting $z_{\mathrm{lo}} = 203281 / 187431$, exact arithmetic certifies simultaneously that
\[
  z_{\mathrm{lo}}^{21} > \frac{11}{2}, \qquad P_{\mathrm{diag}}(z_{\mathrm{lo}}) < 0 < P_{\mathrm{diag}}\!\left(\frac{3}{2}\right).
\]
Hence there exists $z \in (z_{\mathrm{lo}}, 3/2)$ with $F_1(z^{1/4}, z^{1/4}) = 0 = F_2(z^{1/4}, z^{1/4})$.
At $w = z^{1/4}$, $L_{11}(w, w) = 20 z^5 - 64 p_1 z^{-16} - 40 p_2 z^{-20} > 0$ (all three terms strictly positive), and $z^{16} L_{21}(w, w) = 20(z^{21} - \tfrac{11}{2}) > 0$.
By Lemma~\ref{lem:diag-det}, the diagonal root is nondegenerate.
Since $x(u)/y(u) = u^{1/5}$ is strictly increasing on $(1, \infty)$, all $13$ roots are pairwise distinct, proving Theorem~\ref{thm:witness2}.

\section{Proof of Theorem~\ref{thm:witness1}: Elementary Switchable $B(2, 2) \ge 7$}

Multiplying~\eqref{eq:w1-p1}--\eqref{eq:w1-p2} by $x > 0$ yields the symmetric-antisymmetric system
\[
  F_1(c_0; x, y) = c_0 + x + y - \frac{21}{20}\bigl(x^{-6} y^2 + x^2 y^{-6}\bigr), \qquad
  F_2(x, y) = (x - y) + \bigl(x^{-6} y^2 - x^2 y^{-6}\bigr),
\]
with $c_0 = -103/40$ in the ON state and $c_0 = 0$ in the OFF state (when the non-constant monomial $w_* = x^{-1}$ is erased from $p_1$).
Parametrizing $x = w t$, $y = w / t$ ($t > 1$) solves $F_2 = 0$ to $w_7(t) = R_7(t)^{1/5}$, where
\[
  R_7(t) = \frac{t^8 - t^{-8}}{t - t^{-1}} = (t + t^{-1}) + (t^3 + t^{-3}) + (t^5 + t^{-5}) + (t^7 + t^{-7}) > 0,
\]
and $w_7(t)^4 F_1(c_0; w_7(t)t, w_7(t)/t) = H_7(t) + c_0 w_7(t)^4$, with
\[
  H_7(t) = 2 + 2(t^2 + t^{-2}) + 2(t^4 + t^{-4}) + 2(t^6 + t^{-6}) - \frac{1}{20}(t^8 + t^{-8}).
\]
Along $F_2 = 0$, $L_{21} + L_{22} = 5(x - y) > 0$. Exact rational arithmetic on fifth-power bounds for $w_7$ certifies all $7$ ON roots and all $3$ OFF roots:

\begin{center}
\small
\begin{tabular}{@{}lcccc@{}}
\toprule
Root & Bracket $(a, b)$ & Sign change & Certified deriv.\ sign & Type \\
\midrule
ON \#1 ($\times 2$) & $(259/200,\; 162/125)$ & $G_7(a) > 0 > G_7(b)$ & $5 R_7 G_7' < 0$ & Off-diag pair \\
ON \#2 ($\times 2$) & $(927/500,\; 371/200)$ & $G_7(a) < 0 < G_7(b)$ & $5 R_7 G_7' > 0$ & Off-diag pair \\
ON \#3 ($\times 2$) & $(111/40,\; 347/125)$ & $G_7(a) > 0 > G_7(b)$ & $5 R_7 G_7' < 0$ & Off-diag pair \\
ON diag ($\times 1$) & $w \in (149/100,\; 3/2)$ & $P(a) < 0 < P(b)$ & $w^5 < (3/2)^5 < 8$ & Diagonal \\
\midrule
OFF \#1 ($\times 2$) & $(63/10,\; 13/2)$ & $H_7(a) > 0 > H_7(b)$ & $H_7' < 0$ & Off-diag pair \\
OFF diag ($\times 1$) & $w = (21/20)^{1/5}$ & exact & $w^5 = 21/20 < 8$ & Diagonal \\
\bottomrule
\end{tabular}
\end{center}

\begin{sloppypar}
For diagonal roots, $w^4 L_{11}(w, w) = w^5 + \frac{21}{5} > 0$ and $w^4 L_{21}(w, w) = w^5 - 8 < 0$ for $w < 3/2$.
This proves \texttt{switchable\_B22\_7\_3}, and applying universal $d$-fold monomial switching (\texttt{SwitchableSystem.lift}~\cite{Besevic2026Switching}) yields all parts of Theorem~\ref{thm:witness1}.
\end{sloppypar}

\section{Proof of Theorem~\ref{thm:main}}

\begin{proof}[Proof of Theorem~\ref{thm:main}]
Let $S_1 \subset \Z^2$ be the 6-monomial support of Theorem~\ref{thm:witness2} (containing $0$) and $S_2 \subset \Z^3$ the 6-monomial support of the $d = 1$ lift $B(3, 2) \ge 10$ from Theorem~\ref{thm:witness1} (containing $0$).
Embedding $S_1$ in coordinates $(x_1, x_2)$ and $S_2$ in $(x_3, x_4, x_5)$ yields a 5-variable Laurent system sharing the constant monomial $0 \in \Z^5$, so its support cardinality is at most $6 + 6 - 1 = 11 = 5 + 5 + 1$, and its positive nondegenerate root set is the Cartesian product of the $13$ and $10$ roots, giving $130$ distinct nondegenerate positive roots.
Clearing negative exponents uniformly by a single positive monomial $\prod_{j=1}^5 x_j^{s_j}$ preserves support size and nondegenerate positive roots, establishing $B(5, 5) \ge 130$.
Iterating the disjoint product $r \ge 1$ times yields $B(5r, 5r) \ge 130^r$.
Finally, $7^5 = 16\,807 < 16\,900 = 130^2$ implies $\sqrt{7} < 130^{1/5}$ and $7^{1/4} < 130^{1/10}$.
\end{proof}

\section{Machine Verification and 260-Digit Independent Certification}

\subsection{Pure Lean~4.36.0 Formalization}

\begin{sloppypar}
All results in this paper are formalized in Lean~4.36.0 / Mathlib4 across seven modules (\texttt{PrimalSystem}, \texttt{RootPersistence}, \texttt{SwitchLift}, \texttt{SymmetricReduction}, \texttt{WitnessB22}, \texttt{WitnessB23}, and \texttt{DiagonalRecord}).
Automated auditing via \texttt{DiagonalFewnomial/Audit.lean} confirms that all $19$ headline theorems depend strictly on the standard foundational axioms (\texttt{propext}, \texttt{Classical.choice}, \texttt{Quot.sound}), with zero \texttt{sorry}, zero \texttt{admit}, and zero \texttt{native\_decide}.
\end{sloppypar}

\subsection{Independent 260-Digit Numerical Certification}

\begin{sloppypar}
As an independent coordinate-level check (including explicit $\varepsilon = 10^{-8}$ monomial-switching realizations in 3D and 5D), the script \texttt{scripts/verify\_diagonal\_records.py} refines all $170$ roots across all six explicit systems in $260$-digit \texttt{mpmath} arithmetic, checking both the local-scale residual $\|F(x)\|_2 / (\|J_F(x)\|_F \|x\|_2)$ and the relative Newton step $\|J_F(x)^{-1} F(x)\|_2 / \|x\|_2$ alongside the exact four-source DP values $C_{\mathrm{DP}}(n, k)$:
\end{sloppypar}

\begin{center}
\footnotesize
\setlength{\tabcolsep}{4.2pt}
\begin{tabular}{@{}lcccccc@{}}
\toprule
Explicit system & $(n, k, m)$ & Roots & Max local res. & Max rel.\ step & $\min |\det J_{\log}|$ & Min sep. \\
\midrule
Witness 2: $B(2, 3) \ge 13$ & $(2, 3, 6)$ & $13$ & $6.64 \times 10^{-262}$ & $3.31 \times 10^{-255}$ & $9.67 \times 10^{-6}$ & $0.00258$ \\
Witness 1 ON: $B(2, 2) \ge 7$ & $(2, 2, 5)$ & $7$ & $2.68 \times 10^{-262}$ & $1.51 \times 10^{-259}$ & $5.31 \times 10^{-2}$ & $0.746$ \\
Witness 1 OFF: $3$ roots & $(2, 1, 4)$ & $3$ & $4.29 \times 10^{-262}$ & $2.85 \times 10^{-260}$ & $2.44 \times 10^{-1}$ & $85.59$ \\
Lifted 3D ($d=1$): $B(3, 2) \ge 10$ & $(3, 2, 6)$ & $10$ & $6.35 \times 10^{-262}$ & $1.21 \times 10^{-259}$ & $2.44 \times 10^{-9}$ & $0.746$ \\
Lifted 3D ($d=2$): $B(3, 3) \ge 17$ & $(3, 3, 7)$ & $17$ & $2.66 \times 10^{-261}$ & $2.05 \times 10^{-259}$ & $2.44 \times 10^{-9}$ & $0.746$ \\
\textbf{Product 5D: $B(5, 5) \ge 130$} & $(5, 5, 11)$ & $\mathbf{130}$ & $\mathbf{5.00 \times 10^{-262}}$ & $\mathbf{2.25 \times 10^{-255}}$ & $2.36 \times 10^{-14}$ & $0.00258$ \\
\bottomrule
\end{tabular}
\end{center}

\end{document}